\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=.93in,right=.93in,top=.79in,bottom=.80in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
  urlcolor=blue!45!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Irrational values of Dirichlet series with growing period},
  pdfauthor={twinheterodox},pdfsubject={Irrational values of periodic Dirichlet series}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\grids}{\mathcal Q}
\newcommand{\moment}{\mathcal L_n}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\dd}{\,\mathrm d}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\fontsize{18}{22}\selectfont Irrational values of Dirichlet series with growing period}
\author{twinheterodox}
\date{18 November 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(f\) be a nonzero rational-valued function of period \(D\). We count
the exponents \(2\le j\le s\) of prescribed parity for which
\(L_f(j)=\sum_{n\ge1}f(n)n^{-j}\) is irrational. For fixed \(0<\eta<1\)
our lower bound of order \(\sqrt{s\log\log s/(D\log(sD))}\) has explicit
constants and holds simultaneously for all \(D\le s^{1-\eta}\) and all
such \(f\). For the real and imaginary parts of the quartic character
modulo five we improve the previous lower-bound coefficient at even
exponents by a factor of \(2/\sqrt3\).
\end{abstract}
\setlength{\abovedisplayskip}{9.5pt plus 2.5pt minus 5pt}
\setlength{\belowdisplayskip}{9.5pt plus 2.5pt minus 5pt}

\section{The count when the period can change}\label{sec:intro}

Fix a positive integer \(D\). Assign rational numbers to its residue
classes, at least one nonzero, and extend them periodically to a function
\(f\). Its Dirichlet series is \(L_f(x)=\sum_{n\ge1} f(n)n^{-x}\) for
\(x>1\). For \(\delta\in\{0,1\}\) write
\[
 N_{f,\delta}(s)=
 \#\{j\in\Z:2\le j\le s,\ j\equiv\delta\pmod 2,\ L_f(j)\notin\Q\}.
\]
The fixed-period bound \cite[Theorem~1.1]{Periodic} holds for all
coefficients once \(s\) is sufficiently large in terms of \(D\).
When \(D\) varies with \(s\), we need one starting cutoff for a whole
range of periods. Here \(D\) can be any period of \(f\), and all
logarithms are natural.

Writing \(\varphi\) for Euler's totient function, set
\begin{equation}\label{eq:constants}
 C_D=\prod_{p\nmid D}\left(1+\frac1{p(p-1)}\right),\qquad
 K_D=\frac{C_D}{\varphi(D)},\qquad
 R_D=\prod_{p\mid D}\left(1+\frac1p\right).
\end{equation}

\begin{theorem}\label{thm:main}
For every \(0<\eta,\varepsilon<1\) there is \(s_0(\eta,\varepsilon)\)
such that, for every integer \(s\ge s_0\), every \(D\le s^{1-\eta}\),
every nonzero rational-valued function \(f\) of period \(D\), and
\(\delta=0,1\),
\begin{equation}\label{eq:main}
 N_{f,\delta}(s)\ \ge\
 (1-\varepsilon)\,2\sqrt{\frac{K_D}{R_D}}\,
 \sqrt{\frac{s\log\log s}{\log(sD)}} .
\end{equation}
If \(f\) vanishes on the nonunits modulo \(D\), one may replace
\(2\sqrt{K_D/R_D}\) by \(2\sqrt{K_D}\).
\end{theorem}

There is also a bound independent of the factorization of \(D\).
Let \(\zeta(x)=\sum_{n\ge1}n^{-x}\) for \(x>1\) be the Riemann zeta
function and set \(\kappa=C_1=\zeta(2)\zeta(3)/\zeta(6)\).
Since \((p^2-p+1)(p+1)=p^3+1\) and \(\prod_p(1+p^{-3})=\zeta(3)/\zeta(6)\),
\[
 D K_D/R_D=\kappa\prod_{p\mid D}(1+p^{-3})^{-1}
       \ \ge\ \zeta(2).
\]
Consequently every profile in Theorem~\ref{thm:main} satisfies
\begin{equation}\label{eq:universal}
 N_{f,\delta}(s)\ \ge\
 (1-\varepsilon)\,\pi\sqrt{\frac23}\,
       \sqrt{\frac{s\log\log s}{D\log(sD)}} .
\end{equation}
If \(\log D=o(\log s)\), the square root in \eqref{eq:main} has the
fixed-period scale \(\sqrt{s\log\log s/\log s}\). For \(D\) of order
\(s^\theta\) the logarithm costs a factor tending to \(1/\sqrt{1+\theta}\).
Even at \(D=\lfloor s^{1-\eta}\rfloor\), \eqref{eq:universal} with \(\varepsilon=\tfrac12\) gives
\(\gg_\eta s^{\eta/2}\sqrt{\log\log s/\log s}\) irrational exponents of
each parity. The coefficients and their denominators may change with \(s\).

\paragraph{Why two counts enter.}
We use grids of fractions \(j/q\) with \(D\mid q\) and \(\varphi(q)\le B\).
Too few irrational exponents would let a linear combination of the grids
eliminate every irrational value. Clearing denominators gives integer
determinants, at least one nonzero. To show its absolute value is less than one,
we count the different fractions sampled. Take \(D=4\).
The \(8\)- and \(12\)-grids both have totient \(4\), so each supplies
one elimination weight at \(B=4\). Assign each fraction to its smallest
supporting grid. The \(8\)-grid receives four fractions, all of reduced
denominator \(8\). The \(12\)-grid receives eight, of reduced denominators
\(3,6,12\). We carry the fraction count into the determinant estimate.
A coarse bound of order \(B^2\) would lose the range of large periods.
For sparse coefficients even the numerator matters, as the quartic
character illustrates in Section~\ref{sec:five}.

\paragraph{Earlier work.}
Fischler's theorem for periodic coefficients \cite[Theorem~2]{Fischler}
allows one to count values outside a fixed finite-dimensional rational
vector space, with a cutoff depending on the period. For real
characters of conductor \(T\ge2\), Kumar and Tosi
\cite[Theorem~1]{KT} state a lower bound of order
\(\sqrt{s/\log s}\) at exponents of opposite parity.\footnote{The proof of
\cite[Theorem~1]{KT} in \href{https://arxiv.org/abs/2610.41458v1}{arXiv:2610.41458v1}
has a gap in its nonvanishing argument. In Lemma~18 (pp.~12--13), take
\(a=b=1\) and \(\ell=h=y=0\). For every sufficiently large admissible
\(n\), the factor at \(j=rn-1\) is \(t\), so \(K_0(0)=0\).
The empty product gives \(g_{0,1,1}(0)=1\), so the lemma would assign a
finite \(p_n\)-adic valuation to zero. Our proof uses
\cite[Proposition~5.4]{FLSZ}.} Mistiaen
\cite[Th\'eor\`eme~1.0.5]{Mistiaen} gives a dimension bound in that
parity for a character of modulus \(N\ge3\) with \(4\nmid N\).
In the determinant approach, Fischler, Lai, Sprang and Zudilin
\cite{FLSZ} combined the elimination method of Fischler, Sprang and
Zudilin \cite{FSZ}, the inverse-totient grids of Lai and Yu \cite{LY},
and the positive Hankel determinant used by Fauzan \cite{Fauzan}.
Their nonvanishing theorem permits signed measures. The reflected-tail
construction for even beta values \cite{Beta} and its periodic extension
\cite{Periodic} use this additional freedom. We use the arithmetic
normalization and the largest-grid witness of \cite{Periodic}. The new
steps are the uniform weighted grid count and a size estimate in terms
of the actual number of fractions, including a separate cost for each
retained numerator.

\section{Counting grids and fractions uniformly}\label{sec:count}

Writing \(q=Dr\) isolates the effect of an increasing period.
The ratio \(\varphi(pD)/\varphi(D)\) is \(p\) if \(p\mid D\) and
\(p-1\) if \(p\nmid D\). Thus each prime divisor of \(r\) new to
\(D\) contributes one factor \(1-1/p\) to \(\varphi(Dr)/(r\varphi(D))\).
Accordingly define
\begin{equation}\label{eq:weights}
 h_D(r)=\prod_{\substack{p\mid r\\p\nmid D}}(1-1/p)^{-1},
 \qquad \lambda_D(r)=\frac{r}{h_D(r)}
                =\frac{\varphi(Dr)}{\varphi(D)},\qquad
 v_D(r)=\prod_{\substack{p\mid r\\p\mid D}}(1-1/p).
\end{equation}
The grid cutoff is \(\lambda_D(r)\le x:=B/\varphi(D)\). A reduced
denominator \(b\) first appears on the grid \(\lcm(b,D)\). Summing
\(\varphi(b)\) over the denominators first appearing at \(Dr\) gives
\(D\lambda_D(r)v_D(r)\) fractions, including
the endpoint for \(b=1\) (Section~\ref{sub:fractions}). We therefore
need a weighted first moment as well as the grid count.

\begin{lemma}\label{lem:means}
For \(w_D=1\) or \(w_D=v_D\), put
\(V_D(x;w)=\sum_{\lambda_D(r)\le x}w_D(r)\), where \(r\ge1\).
As \(x\to\infty\), uniformly over all positive integers \(D\),
\begin{align}
 V_D(x;w)&=x(c_D(w)+o(1)),\label{eq:mean}\\
 \sum_{\lambda_D(r)\le x}\lambda_D(r)w_D(r)
      &=\frac{x^2}{2}(c_D(w)+o(1)),\label{eq:firstmoment}\\
 c_D(1)&=C_D,\qquad c_D(v)=C_D\prod_{p\mid D}(1-p^{-2}).\notag
\end{align}
Both constants lie between \(1/\zeta(2)\) and \(\kappa\), so the
errors are also uniform in relative terms.
\end{lemma}

\begin{proof}
For \(D=1\), Erd\H{o}s credits the linear asymptotic to joint work with
Tur\'an \cite[p.~540]{Erdos} and controls the tail by a second moment of
\(r/\varphi(r)\) \cite[pp.~543--544]{Erdos}. Dressler
\cite[Theorem~1.1]{Dressler} computes \(\kappa\). For varying \(D\)
and both weights, we truncate at a fixed prime cutoff \(y\). Both products
then have one common period, regardless of \(D\). We first bound the
truncation error.

Write \(h(r)=r/\varphi(r)\). Expanding \(h(r)^2\) over its squarefree
divisors and using \(\lfloor T/d\rfloor\le T/d\) gives
\[
 \sum_{r\le T}h(r)^2\le JT,\qquad
 J=\prod_p\left(1+\frac{(1-1/p)^{-2}-1}{p}\right)<\infty .
\]
The coefficients are nonnegative and the factors of \(J\) are
\(1+O(p^{-2})\). For \(R\ge2\) and \(x\ge1\) this implies
\begin{equation}\label{eq:tail}
 \#\{r>Rx:r\le xh(r)\}\ll x/R.
\end{equation}
Indeed on \(2^kRx<r\le 2^{k+1}Rx\) we need \(h(r)>2^kR\).
Summing the second-moment bounds \(2Jx/(2^kR)\) proves \eqref{eq:tail}.

A subscript \(y\) will mean that only primes \(p\le y\) are kept.
Writing \(\mu\) for the M\"obius function, the expansion
\(h(r)=\sum_{d\mid r}\mu(d)^2/\varphi(d)\) gives
\[
 \frac1T\sum_{r\le T}(h_D(r)-h_{D,y}(r))\le e_y,\qquad
 e_y=\sum_{\substack{d\ge1\\\exists p\mid d,\ p>y}}
                  \frac{\mu(d)^2}{d\varphi(d)}\longrightarrow0 .
\]
The full series converges to \(\kappa\). Also
\(0\le v_{D,y}(r)-v_D(r)\le\sum_{p\mid r,\,p>y}1/p\). Its mean
over \(r\le T\) is at most \(u_y=\sum_{p>y}p^{-2}\). These bounds
hold for all \(D\).

Let \(P_y=\prod_{p\le y}p\). Both truncated products are periodic
modulo \(P_y\). In a residue class \(a\) the cutoff is now the
ordinary interval \(r\le xh_{D,y}(a)\). Summing over classes gives
\[
 \sum_{r\le xh_{D,y}(r)} w_{D,y}(r)
   =x M_{D,y}+O(P_y),\qquad
 M_{D,y}=\frac1{P_y}\sum_{a\bmod P_y}h_{D,y}(a)w_{D,y}(a).
\]
By the Chinese remainder theorem the mean factors over primes.
For \(p\nmid D\) its factor is \(1+1/[p(p-1)]\). For \(p\mid D\)
it is \(1\) at weight \(1\), and \(1-p^{-2}\) at weight \(v_D\).
Thus \(\lvert M_{D,y}-c_D(w)\rvert\ll u_y\) uniformly.

To restore the full cutoff, discard \(r>Rx\) from both counts by
\eqref{eq:tail}. Restoring the weights below \(Rx\) costs at most
\(Rxu_y\). Given \(\tau>0\), at most \(Rxe_y/\tau\) integers there
have \(h_D-h_{D,y}>\tau\). Every other change of membership lies in
\[
 xh_{D,y}(r)<r\le x(h_{D,y}(r)+\tau).
\]
In each class modulo \(P_y\) this interval has length \(\tau x\), so
the total number of changes is at most \(\tau x+P_y\). After division
by \(x\) the combined errors are
\[
 \ll R^{-1}+R(u_y+e_y/\tau)+\tau+P_y/x+u_y .
\]
Take \(R\) large, then \(\tau\) small, then \(y\) large, and finally
\(x\) large. This proves \eqref{eq:mean} with choices independent of \(D\).

For the weighted sum, partial summation gives the exact expression
\(xV_D(x;w)-\int_0^x V_D(t;w)\dd t\), including the terms at the
endpoint. Since \(\lambda_D(r)\ge\varphi(r)\ge1\), the count vanishes
below \(1\). It is \(O(t)\) for \(t\ge1\) by \eqref{eq:tail}. For
any fixed \(t_0\) the part of the integral below \(t_0\) costs
\(O(t_0^2)\). Above \(t_0\) the relative error in \eqref{eq:mean}
can be made uniformly small by taking \(t_0\) large. This proves
\eqref{eq:firstmoment}.
\end{proof}

\subsection{The fractions that the grids sample}\label{sub:fractions}
Let \(\grids=\{q\ge1:D\mid q,\ \varphi(q)\le B\}\). For
\(x=B/\varphi(D)\to\infty\), Lemma~\ref{lem:means} gives
\begin{equation}\label{eq:gridcount}
 |\grids|=(1+o(1))K_D B
\end{equation}
uniformly in \(D\). Keep the endpoint \(1\) separate. For a general
profile let \(\Theta\) comprise the reduced fractions \(a/b\in(0,1)\)
with \(\varphi(\lcm(b,D))\le B\). These are exactly the proper
fractions on our grids. Indeed \(\lcm(b,D)\) divides every supporting
grid denominator and is itself admissible if its totient is at most
\(B\). We used that divisibility implies the corresponding inequality
of totients. For \(f\) supported on units, an active fraction \(j/q\)
has \(\gcd(j,D)=1\), so its reduced denominator remains a multiple
of \(D\). Here take all proper reduced fractions with denominator
in \(\grids\). Both choices are closed under \(\theta\mapsto1-\theta\).

Write \(h=|\Theta|\), \(H=h+1\), and set
\[
 G=\begin{cases}K_D,&\text{for the choice on units},\\
                  K_D R_D,&\text{for the general choice}.\end{cases}
\]
We claim that, uniformly as \(B/\varphi(D)\to\infty\),
\begin{equation}\label{eq:H}
 H=(1+o(1))GB^2/2.
\end{equation}
On units we have
\(h=\varphi(D)\sum_{\lambda_D(r)\le x}\lambda_D(r)-\mathbf 1_{D=1}\).
Apply \eqref{eq:firstmoment} with weight one. The endpoint does not
affect the asymptotic since \(K_DB^2=C_D\varphi(D)x^2\ge x^2\).

For general coefficients, a point \(j/(Dr)\), \(1\le j\le Dr\), lies on
the \(Du\)-grid precisely when \(r\mid uj\). Its smallest supporting
grid therefore has denominator \(Dr/\gcd(j,r)\). It first appears at
\(Dr\) precisely when \(\gcd(j,r)=1\), giving \(D\varphi(r)\) points,
including the endpoint when \(r=1\). Grouping by reduced denominator
\(b\) and using the Euler product for \(\varphi(r)=\lambda_D(r)v_D(r)\)
gives
\begin{equation}\label{eq:fiber}
 \sum_{\lcm(b,D)=Dr}\varphi(b)
  =\varphi(Dr)\!\prod_{\substack{p\mid D\\p\nmid r}}(1-1/p)^{-1}
  =D\lambda_D(r)v_D(r).
\end{equation}
In the example \(D=4\), the \(8\)-grid contributes \(\varphi(8)=4\)
and the \(12\)-grid contributes \(\varphi(3)+\varphi(6)+\varphi(12)=8\).
Sum \eqref{eq:fiber} and apply \eqref{eq:firstmoment}
with weight \(v_D\). Since \(D c_D(v)/\varphi(D)^2=K_D R_D\),
this proves \eqref{eq:H}.

\subsection{The cost of a selected fraction}\label{sub:price}
A reduced fraction \(\theta=a/b\) enters the numerator of our moment
function as a shift in a product of \(n\) linear factors. Section~\ref{sub:integer}
will clear its denominators at a cost of at most the \(n\)-th power
of \(b\prod_{p\mid b}p^{1/(p-1)}\). Put
\begin{equation}\label{eq:A}
 A=\prod_{a/b\in\Theta}\left(b\prod_{p\mid b}p^{1/(p-1)}\right).
\end{equation}
Even when just some reduced numerators at a denominator are retained,
\begin{equation}\label{eq:Aprice}
 \log A\le h\bigl(\log B+O((\log\log(3B))^2)\bigr)\qquad (B\ge2).
\end{equation}
Indeed \(\varphi(b)\le B\). If \(b\) has \(k\) distinct prime divisors,
the \(j\)-th smallest is at least \(j+1\). Hence
\(b/\varphi(b)\le\prod_{j=1}^k(j+1)/j=k+1\le1+\log b/\log2\).
This first gives \(\log b\le2\log B+O(1)\), then by substitution
\(\log b\le\log B+O(\log\log(3B))\).
For \(t=\max(2,\log(2b))\), the part of \(\sum_{p\mid b}\log p/(p-1)\)
from \(p\le t\) is at most
\(\sum_{2\le j\le t}\log j/(j-1)\ll(\log(2t))^2\).
The part from \(p>t\) is at most \(\log b/(t-1)\). Summing over
the \(h\) fractions gives \eqref{eq:Aprice}.

\section{An integer determinant on the selected fractions}\label{sec:det}

Fix a cutoff \(s\equiv\delta\bmod 2\) and put \(e=(-1)^s\). If
\(f(j)=ef(-j)\) on every residue class, Section~\ref{sec:choose}
uses Fourier series to give the count directly. Here a class with
\(f(j)\ne ef(-j)\) will give nonvanishing. Multiplication by a
nonzero integer preserves
irrationality, so assume \(f\) is integral. Fix \(B\) with
\(\grids\ne\varnothing\). Here we allow any finite reflection-closed
\(\Theta\subset\Q\cap(0,1)\) containing every proper fraction \(j/q\)
with \(f(j)\ne0\) on the grids. This permits the smaller choice of
numerators in Section~\ref{sec:five}.

If \(N_{f,\delta}(s)<|\grids|\), there are integers \(w_q\), not all
zero, satisfying
\begin{equation}\label{eq:eliminate}
 \sum_{q\in\grids}w_q q^j=0
 \quad\text{for every irrational \(L_f(j)\) counted by \(N_{f,\delta}(s)\).}
\end{equation}
These are fewer homogeneous rational equations than unknowns. Let
\(A_0\) be a positive integer clearing all rational \(L_f(j)\) in
the same range and parity. The quantities \(s,D,f,B,w_q,A_0\)
stay fixed as the auxiliary integer \(n\) grows.

Take even \(n\) divisible by each \(p-1\) for the primes dividing
the denominators of \(\Theta\). Then \(A^n\) is integral. For the
rising factorial \((t)_r=t(t+1)\cdots(t+r-1)\) put
\[
 R_n(t)= A^n(n!)^{s-h}
   \frac{\prod_{\theta\in\Theta}(t+\theta)_n}{(t)_{n+1}^{s}} .
\]
Reflection gives \(R_n(-n-t)=eR_n(t)\). For
\(\deg U\le(n+1)s-nh-2\) define the convergent linear functional
\begin{equation}\label{eq:moment}
 \moment(U)= A_0\sum_{q\in\grids}w_q\sum_{j=1}^q f(j)
 \sum_{v\ge0}\left.
 R_n(t)\bigl(U(t+n/2)+U(-t-n/2)\bigr)\right|_{t=v+j/q}.
\end{equation}
Let \(d_n=\lcm(1,\ldots,n)\). For each \(i\) put
\(E_{n,i}=(n!)^{\lfloor i/n\rfloor}(i\bmod n)!\) and
\(U_i(z)=(z)_i/E_{n,i}\). Write
\(\Delta_{n,m}=\det_{0\le i,j<m}\moment(z^{i+j})\) for the
monomial determinant. The integer we must make small is
\begin{equation}\label{eq:J}
 \boxed{\displaystyle
 J_{n,m}=\det_{0\le i,j<m}\!\bigl(d_n^s\moment(U_iU_j)\bigr)
        =\frac{d_n^{sm}}{\prod_{0\le i<m}E_{n,i}^2}\,\Delta_{n,m}.}
\end{equation}
The two changes of basis, in the rows and in the columns, each have
diagonal \(1/E_{n,i}\). On the left the rising factorials let us prove
integrality. On the right we can estimate \(\Delta_{n,m}\) using monic
polynomials that vanish at the first points on both tails (Section~\ref{sec:size}).

\subsection{Arithmetic for a partial set of numerators}\label{sub:integer}
For \(2m\le(n+1)s-nh\), each entry \(d_n^s\moment(U_iU_j)\)
in \eqref{eq:J} belongs to \(\Z\). We give the argument because
removing individual numerators changes the cost \(A\) of the original
construction \cite[Section~2]{Periodic}. Its arithmetic basis is
from \cite[Proposition~3.2]{FLSZ}.

For \(U=U_iU_j\), write the proper rational function
\(G_U(t)=R_n(t)[U(t+n/2)+U(-t-n/2)]\) in \eqref{eq:moment} as
\(\sum_{k=0}^n\sum_{\ell=1}^s a_{\ell,k}/(t+k)^\ell\).
First, \(d_n^{s-\ell}a_{\ell,k}\in\Z\). Following Sprang's progression
count and partial-fraction argument \cite[Lemmas~1.2--1.3]{Sprang},
we check the Taylor coefficients at \(-k\) for one shift \(\theta=a/b\). Set
\[
 M_b=b^n\prod_{p\mid b}p^{\lfloor n/(p-1)\rfloor}.
\]
In \(M_b(t+a/b)_n/n!\), the \(b^n\) clears all denominators from
\(a/b\), and for \(p\mid b\) the extra power covers \(v_p(n!)\).
For \(p\nmid b\), at an integer center the progression of step \(b\)
has at least \(\lfloor n/p^j\rfloor\) multiples of \(p^j\). Each
summand of an order-\(u\) Taylor coefficient deletes \(u\) factors,
losing at most \(u\) such multiples at each level \(p^j\le n\).
Hence \(d_n^u\) clears that coefficient. The product of the \(M_b\),
one per selected fraction, divides \(A^n\). The integer-shifted
rising factorials in \(U_i,U_j\) split into blocks \((z+c)_r/r!\)
of lengths \(r\le n\) and obey the same bound. Finally,
\(n!(t+k)/(t)_{n+1}\) has integral constant at \(-k\), and each
inverse gap in its expansion has denominator dividing \(d_n\).
Multiplication gives the claim at order \(u=s-\ell\).

Write \(\rho_\ell=\sum_{k=0}^n a_{\ell,k}\). The rational function
is \(O(t^{-2})\), so \(\rho_1=0\). Reflection exchanges \(-k\) and
\(-(n-k)\) with coefficient sign \((-1)^{s+\ell}\), so only orders
of parity \(\delta\) survive in \(\rho_\ell\). At an active shift
\(\theta=j/q\) the finite correction is
\[
 E_U(\theta)=-\sum_{k=1}^n\sum_{v=0}^{k-1}\sum_{\ell=1}^s
                    \frac{a_{\ell,k}}{(v+\theta)^\ell}.
\]
For \(\theta=1\) the multiplier \(d_n^s\) clears each term.
For a proper shift, fix one prime \(p\) and one \(k,v\).
If \(v_p(v+\theta)\le v_p(d_n)\), each term is \(p\)-integral
after scaling. Otherwise put \(t_0=-k+v+\theta\). This is a regular
point at which the reflected numerator factor \((t+1-\theta)_n\)
vanishes. The sum at pole \(k\) therefore equals the negative sum
at the other poles. For \(k'\ne k\),
\(v_p(t_0+k')=v_p(k'-k)\le v_p(d_n)\). This proves the integrality
of the grouped correction by the numerator-zero argument of
\cite[Lemma~1.4]{Sprang} and \cite[Lemma~2]{FSZ}, in the reflected
form of \cite[Section~2]{Periodic}.

For \(\ell=1\) truncate at a common upper limit and then pass to
infinity using \(\rho_1=0\). With
\(\zeta(\ell,\theta)=\sum_{v\ge0}(v+\theta)^{-\ell}\) for \(\ell>1\),
reindexing each partial fraction gives
\[
 \sum_{v\ge0}G_U(v+\theta)
    = E_U(\theta)
      +\sum_{\substack{2\le\ell\le s\\ \ell\equiv s\bmod 2}}
              \rho_\ell\,\zeta(\ell,\theta).
\]
The coefficients \(\rho_\ell\) are the same at every shift. Summing
on the \(q\)-grid gives
\(\sum_{j=1}^q f(j)\zeta(\ell,j/q)=q^\ell L_f(\ell)\) by periodicity.
Equation~\eqref{eq:eliminate} therefore removes the irrational terms, and the
factors \(A_0,d_n^s\) clear the rational ones. This proves the
entrywise assertion in \eqref{eq:J}.

\subsection{A nonzero determinant}\label{sub:nonzero}
The weights \(w_q\) in \eqref{eq:eliminate} may have either sign.
Let \(j_0\le D\) be the first positive integer with \(f(j_0)\ne ef(-j_0)\),
and \(q_*\) the largest denominator with \(w_{q_*}\ne0\). Its grid
detects this mismatch at \(\theta_*=j_0/q_*\). Every smaller grid that
samples \(\theta_*\) sees a positive integer \(q\theta_*<j_0\), where
the reflected values still agree. The nonvanishing argument of
\cite[Section~3]{Periodic} uses this surviving mismatch.

More precisely, put \(d=s+h+2\) and \(T=(n+1)s-nh-1\).
If \(d\le T\), then for every integer \(M\ge1\) such that
\(2(M+d-1)-2<T\), there exists
\begin{equation}\label{eq:window}
 M\le m\le M+d-1\qquad\text{with }\Delta_{n,m}\ne0 .
\end{equation}
We verify the hypotheses of the signed-moment criterion
\cite[Lemma~5.1 and Proposition~5.4]{FLSZ}. Put
\(X=\Z+(\Theta\cup\{1\})\) and define the one-periodic weight
\(W(x)=\sum_{q\in\grids,\,qx\in\Z}w_q f(qx)\).
Writing \(S(z)=R_n(z-n/2)\), the two tails of \eqref{eq:moment}
give a signed measure on \(X\) with masses
\[
 a_x=\begin{cases}
 A_0W(x)S(x),& x>n/2,\\
 eA_0W(-x)S(x),&x<-n/2,\\
 0,& |x|\le n/2 .
 \end{cases}
\]
Extend \(a_x\) by zero off \(X\). Since \(S(x)=O(|x|^{-T-1})\),
the absolute moments through degree \(T-1\) exist. The quotient of
successive values of \(S\) gives the recurrence \(P(x)a_{x+1}=Q(x)a_x\)
with
\begin{align*}
 P(z)&=(z+1+n/2)^{s+1}(z-n/2)\prod_{\theta\in\Theta}(z+\theta-n/2),\\
 Q(z)&=(z-n/2)^{s+1}(z+1+n/2)\prod_{\theta\in\Theta}(z+\theta+n/2).
\end{align*}
Indeed \(S(z+1)/S(z)=Q(z)/P(z)\). At the fractional boundaries
\(x=n/2-1+\theta\) and \(x=-n/2-\theta\), the required zero occurs
in \(P\) and \(Q\), respectively, by reflection of \(\Theta\).
The extra linear factors handle \(x=n/2\) and \(x=-n/2-1\).
Both polynomials have degree \(d\).

By \cite[Lemma~5.1]{FLSZ}, the Cauchy transform
\(F(z)=\sum_{x\in X}a_x/(z-x)\) satisfies
\(P(z)F(z+1)-Q(z)F(z)=C(z)\) for a polynomial \(C\). A rational
solution \(r\) of the same equation would make \((F-r)/S\)
one-periodic. At the fraction \(\theta_*\) chosen above, every smaller
grid contributes zero to the difference. Hence
\[
 W(\theta_*)-eW(-\theta_*)=w_{q_*}\bigl(f(j_0)-e f(-j_0)\bigr)\ne0.
\]
The class of \(\theta_*\) is in \(X\), even if only its reflection
has nonzero weight or if \(\theta_*=1\). At \(k+\theta_*\) and
\(-k+\theta_*\) for large integers \(k\), the residues of
\((F-r)/S\) are \(A_0W(\theta_*)\) and \(eA_0W(-\theta_*)\).
Here a missing mass contributes residue zero. The two points differ
by \(2k\), so these unequal residues contradict one-periodicity.
This excludes a rational solution. Proposition~5.4 of \cite{FLSZ}
now gives \eqref{eq:window}.

\section{Bounding the determinant by the number of shifts}\label{sec:size}

The grids supply \(|\grids|\) elimination variables, but their active
fractions at a fixed level lie at just \(H\) possible positions
on each tail. A polynomial of degree \(2H\) can vanish at all
these positions. Repeating this for successive levels forces
high-degree moments to start farther out where \(R_n\) is small.
We keep this degree cost \(2H\) in the analytic basis of
\cite[Section~4]{FLSZ}, as adapted in \cite[Section~5]{Periodic}.

\begin{proposition}\label{prop:size}
Fix the data of Section~\ref{sec:det}. There is a constant \(C_0>0\)
independent of \(n,m\) such that, for sufficiently large admissible
\(n\) and \(2m\le(s-H-10)n\),
\begin{equation}\label{eq:size}
 |J_{n,m}|\le (C_0m)^m A^{mn}
 \exp\!\bigl(m^2+(2s+10H)mn\bigr)
 \left(\frac{10Hn}{m}\right)^{(s-H)mn-2m^2}.
\end{equation}
\end{proposition}

\begin{proof}
Let \(\nu_i=\lfloor i/(2H)\rfloor\) and choose the monic polynomial
\[
 V_i(z)=z^{i-2H\nu_i}
    \prod_{\theta\in\Theta\cup\{1\}}\prod_{0\le v<\nu_i}
       \bigl(z^2-(n/2+v+\theta)^2\bigr).
\]
On each later level \(t=v+j/q\), every positive root in the product
is at most \(t+n/2\). Each quadratic factor at either sign of
\(t+n/2\) thus has absolute value at most \((t+n/2)^2\), giving
\(\lvert V_i(\pm(t+n/2))\rvert\le(t+n)^i\).
Let \(S_i\) be the sum of these squared polynomial values with the
absolute masses of the individual summands in \eqref{eq:moment}.
Cauchy--Schwarz gives
\(\lvert\moment(V_iV_j)\rvert\le(S_iS_j)^{1/2}\). The monic change
of basis preserves the moment determinant. Its expansion therefore
gives \(\lvert\Delta_{n,m}\rvert\le m!\prod_{i<m}S_i\).

Write \(B_0=1+\max\grids\). For \(1\le k\le n\) we have
\(t+k\ge k(1+t/n)\). Also \(B_0t\ge 1+t/n\) because
\(t\ge1/(B_0-1)\). Hence
\[
 (t)_{n+1}\ge(n!/B_0)(1+t/n)^{n+1},\qquad
 0<R_n(t)\le B_0^s A^n\exp(hn)(1+t/n)^{-((n+1)s-nh)} .
\]
For the second estimate use \((t+\theta)_n\le(t+n)^n\)
and \(n!\ge(n/\mathrm e)^n\). Set
\(e_i=(n+1)s-nh-2i\) and \(E=(s-H)n-2m\). For \(i<m\) we have
\(e_i-1\ge E\ge10n\). Comparing the decreasing summand with its
integral gives, uniformly in \(0<\theta\le1\),
\[
 \sum_{v\ge\nu_i}(1+(v+\theta)/n)^{-e_i}
 \le (1+\nu_i/n)^{-e_i}
       +\frac{n}{e_i-1}(1+\nu_i/n)^{1-e_i}
 \le 2(1+\nu_i/n)^{1-e_i}.
\]
Since \(1+\nu_i/n\ge\max(1,(i+1)/(2Hn))\), the last power is at
most \((2Hn/(i+1))^E\). Absorbing the fixed weights into
\(C_0=4A_0 B_0^s\max_j|f(j)|\sum_{q\in\grids}q|w_q|\) gives
\[
 S_i\le C_0 A^n\exp(hn)n^{2i}
                   \left(\frac{2Hn}{i+1}\right)^E .
\]
The product over \(i<m\) contributes
\(n^{m(m-1)}\bigl((2Hn)^m/m!\bigr)^E\).
The first factor is canceled by the arithmetic basis in \eqref{eq:J}.
Indeed \(d_n\le\exp(2n)\) for sufficiently large \(n\), by the prime
number theorem, and \(\log E_{n,i}\ge i\log n-i-n\).
For the latter write \(i=an+r\) and use
\(\log r!\ge r\log r-r\) and \(r\log(r/n)\ge-n\), with
\(0\log0=0\). Thus the multiplier of \(\Delta_{n,m}\) in
\eqref{eq:J} is at most \(n^{-m(m-1)}\exp(m^2+2(s+1)mn)\).
Using \(m!\ge(m/\mathrm e)^m\) inside the power \(E\), \(m!\le m^m\)
outside it, \(2\mathrm e\le10\), and \(h+2\le10H\) proves
\eqref{eq:size}.
\end{proof}

For one fixed cutoff choose \(C>0\) with \(2C<s-H-10\). Use
\(M=\lceil Cn\rceil\) in \eqref{eq:window}. The window length \(d\)
is fixed as \(n\to\infty\), so the moment, degree and size hypotheses
hold throughout the window for large admissible \(n\). Choose \(m\)
there with \(\Delta_{n,m}\ne0\). By \eqref{eq:J}, \(|J_{n,m}|\ge1\).
Divide the logarithm of \eqref{eq:size} by \(mn\) and let \(n\)
grow. Since \(m/n\to C\), this gives
\begin{equation}\label{eq:finite}
 0\le \log A+C+2s+10H+(s-H-2C)\log(10H/C).
\end{equation}
The term \(\log(C_0m)/n\) has vanished for these fixed data. This
is where the coefficient heights of \(f\), the denominator \(A_0\)
and the size of the eliminating weights leave the proof. We may now
vary the entire profile and its period.

\section{Proof of the growing-period bound}\label{sec:choose}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume first that \(s\equiv\delta\bmod 2\) and \(f(j)\ne(-1)^s f(-j)\)
for some \(j\). In \eqref{eq:finite} the
term \(\log A\) pays for the selected fractions. The negative term
comes from the choice of moment size \(m\sim Cn\). We want \(C\)
large relative to \(H\), so that \(10H/C\) is small, and \(C=o(s)\)
to preserve the coefficient \(s-H-2C\). At the scale verified below,
the negative term has size \(s\log\log s\). There are about \(GB^2/2\)
shifts, each costing at most \((\tfrac12+o(1))\log(sD)\) in \(\log A\).
Balancing \((GB^2/4)\log(sD)\) against \(s\log\log s\) gives the factor
of \(2\) in our choice of \(B\). For a fixed \(0<\rho<1\) take
\begin{equation}\label{eq:BC}
 B=2(1-\rho)\sqrt{\frac{s\log\log s}{G\log(sD)}},
 \qquad C=\frac{s}{\log\log s}.
\end{equation}
The factor \(1-\rho\) leaves the strict margin in the final inequality.

For use of Lemma~\ref{lem:means}, observe first that
\[
 \varphi(D)^2G=
 \begin{cases}
 C_D\varphi(D),&\text{on units},\\
 C_DD\prod_{p\mid D}(1-p^{-2}),&\text{in general}.
 \end{cases}
\]
Both are at most \(\kappa D\). Since \(D\le s^{1-\eta}\) and
\(\log(sD)\le2\log s\), we have
\[
 x=\frac{B}{\varphi(D)}
     \gg_\rho s^{\eta/2}\sqrt{\frac{\log\log s}{\log s}}
     \longrightarrow\infty
\]
uniformly. Also \(G\ge1/D\), so
\(\log B\le(\tfrac12+o(1))\log(sD)\). Inserting \eqref{eq:BC}
in \eqref{eq:H} and then in \eqref{eq:Aprice} gives
\begin{align}
 H&=\bigl(2(1-\rho)^2+o(1)\bigr)\frac{s\log\log s}{\log(sD)},
           \label{eq:hscale}\\
 \log A&\le\bigl((1-\rho)^2+o(1)\bigr)s\log\log s. \label{eq:ascale}
\end{align}
Here \((\log\log(3B))^2=o(\log(sD))\). All errors are uniform in
\(D\) and in the two choices of support, for fixed \(\rho,\eta\).
In particular \(H=o(s)\) and \(2C<s-H-10\) for large \(s\).
Equation~\eqref{eq:hscale} also gives
\[
 \log(10H/C)
   =-\log\log(sD)+2\log\log\log s+O_\rho(1)
   =-(1+o(1))\log\log s.
\]
If \(N_{f,\delta}(s)<|\grids|\), inequality~\eqref{eq:finite} now
implies \(0\le((1-\rho)^2-1+o(1))s\log\log s\), a contradiction.
By \eqref{eq:gridcount} the number of irrational exponents is therefore
at least
\begin{equation}\label{eq:aligned}
 |\grids|=(1-\rho+o(1))\frac{2K_D}{\sqrt G}
                 \sqrt{\frac{s\log\log s}{\log(sD)}} .
\end{equation}
The order of the two limits matters. We derived \eqref{eq:finite}
at each fixed \(s,D,f\) before taking \(s\to\infty\) here.

For matching parity, \(f(-j)=(-1)^s f(j)\) for every \(j\).
The finite Fourier expansion of \(f\) and the Bernoulli Fourier
formula \cite[\S24.8(i)]{DLMF} show that \(L_f(j)\) is an algebraic
multiple of \(\pi^j\) at each eligible \(j\)
\cite[Section~6]{Periodic}. Each nonzero value is therefore
transcendental. To see the dependence of the zero count on \(D\),
write \(\Gamma(x)L_f(x)\) for \(x>1\) as the Mellin transform of
\[
 t\longmapsto\frac{\sum_{r=1}^D f(r)e^{-rt}}{1-e^{-Dt}}.
\]
The numerator divided by \(e^{-t}\) is a nonzero polynomial in
\(e^{-t}\) of degree at most \(D-1\). Its number of changes of sign
bounds the number of distinct real zeros of the transform. Indeed, if
\(t_0\) is a sign-change point, multiplication of the integrand by
\(\log(t/t_0)\) removes that sign change. With \(F(x)\) denoting the
original transform, the new transform is \(t_0^x(t_0^{-x}F(x))'\).
Rolle's theorem and induction give the bound, starting with an
integrand of constant sign. Differentiation is valid locally for
\(x>1\) after any finite number of logarithmic factors.
It follows that at most \(D-1\) eligible exponents give zero.
For \(D\le s^{1-\eta}\) this leaves at least \(s/3\) for all
sufficiently large \(s\). This exceeds the required bound, since
\(K_D/\sqrt G\le\sqrt\kappa\).

Finally let \(\sigma\) be the largest integer at most \(s\) of parity
\(\delta\). Since \(s-1\le\sigma\le s\), we have
\(s^{1-\eta}\le\sigma^{1-\eta/2}\) for large \(s\). Apply the
parity-aligned argument with \(\eta/2\) at \(\sigma\). The ratio of
the square-root factors at \(\sigma\) and \(s\) tends to one uniformly
because \(\log(sD)\ge\log s\). Take \(\rho=\varepsilon/4\) and
enlarge \(s_0\) to obtain \eqref{eq:main} for either parity.
\end{proof}

\section{Two sparse profiles modulo five}\label{sec:five}

The real and imaginary parts of the quartic character \(\chi\) with
\(\chi(2)=i\) are supported on \(\{1,4\}\) and \(\{2,3\}\) modulo
five, respectively. Their Dirichlet values at real arguments are the real
and imaginary parts of \(L_\chi\), and \(\chi(-1)=i^2=-1\) gives both
profiles odd parity. Both series are positive for real \(x>1\), since
their successive blocks are \((5k+1)^{-x}-(5k+4)^{-x}\) and
\((5k+2)^{-x}-(5k+3)^{-x}\), respectively, for \(k\ge0\).
At every odd integer \(j\ge3\), the two values are therefore nonzero
algebraic multiples of \(\pi^j\) by Section~\ref{sec:choose}, hence
transcendental.

For the even-exponent count, consider the first support pair and
reduced denominator \(10\). On the \(10\)-grid, \(1/10\)
is available but \(3/10\) samples the other pair. The \(20\)-grid
supplies \(3/10=6/20\), since \(6\equiv1\bmod5\), at a totient cost
of \(8\) instead of \(4\). On an odd denominator the same doubling
leaves its totient unchanged. Keeping track of this difference reduces
the number of shifts while leaving the number of eliminating weights
unchanged.

\begin{corollary}\label{cor:five}
Let \(f\) be a nonzero rational-valued function of period five whose
support is contained in either \(\{1,4\}\) or \(\{2,3\}\) modulo five.
For every \(\varepsilon>0\), for all sufficiently large \(s\)
independent of \(f\), and for either parity,
\[
 N_{f,\delta}(s)\ge (1-\varepsilon)\,4\sqrt{K_5/3}\,
                         \sqrt{\frac{s\log\log s}{\log s}},
 \qquad K_5=\frac{5\kappa}{21}.
\]
For \(\operatorname{Re}\chi\) and \(\operatorname{Im}\chi\) this
improves the previous fixed-period lower-bound coefficient
\(2\sqrt{K_5}\) at even exponents by the factor \(2/\sqrt3\).
\end{corollary}

\begin{proof}
Use the same grids \(5\mid q,\ \varphi(q)\le B\). For \(\Theta\)
retain the fractions sampled by the chosen residue pair. This set is
reflection-closed even if \(f\) is nonzero at just one member of the
pair. A proper reduced \(a/b\) occurs if \(q=kb\) is admissible and
\(ka\) belongs to the pair modulo five. This forces \(5\nmid k\) and
\(5\mid b\). For a numerator in the chosen pair, \(k=1\) works as
soon as \(\varphi(b)\le B\). For the complementary pair, \(k=2\)
works at a cost ratio \(\varphi(2b)/\varphi(b)\) of one on odd \(b\)
and two on even \(b\). Every \(k\ge3\) has
\[
 \frac{\varphi(kb)}{\varphi(b)}
 = k\prod_{\substack{p\mid k\\p\nmid b}}(1-1/p)\ge\varphi(k)\ge2 .
\]
Thus odd denominators use all numerators up to the full cutoff. For
even denominators exactly the complementary half of numerators has
the stricter cutoff \(\varphi(b)\le B/2\). It is half because reduction
of units modulo \(b\) onto units modulo five is surjective with
equal fibers.

Write \(U_D(y)=\sum_{D\mid b,\,\varphi(b)\le y}\varphi(b)\).
Equation~\eqref{eq:firstmoment} at fixed \(D\) gives
\(U_D(y)=(K_D/2+o(1))y^2\). Since the even denominators are precisely
the multiples of ten among the multiples of five, the number of
retained proper fractions is
\[
 h=U_5(B)-\tfrac12\bigl(U_{10}(B)-U_{10}(B/2)\bigr)
   =\frac{B^2}{2}\bigl(K_5-\tfrac38K_{10}+o(1)\bigr).
\]
By \eqref{eq:constants}, \(K_{10}/K_5=2/3\), so this gives
\(G_*=3K_5/4\) in \eqref{eq:H}. Restricting to one residue pair keeps
every grid and uses asymptotically three quarters as many shifts as
retaining all units.
The cost bound \eqref{eq:Aprice}
and the integrality argument of Section~\ref{sub:integer} both apply
to individual selected numerators. Use \(G_*\) in \eqref{eq:BC}.
The proof of \eqref{eq:aligned} now yields \(2K_5/\sqrt{G_*}
=4\sqrt{K_5/3}\), and \(\log(5s)/\log s\to1\).
At matching parity the same zero bound applies.
\end{proof}

\paragraph{Verification.}
Independent AI agents reviewed the 18 November 2026 research proof
and first manuscript draft for correctness and exposition. A final
independent audit of the exposition revision verified
Theorem~\ref{thm:main} and Corollary~\ref{cor:five}. The accompanying program
\texttt{checks/check\_grids.py} in the paper project reconstructs the
fractions directly and verifies the finite grid identities in
Sections~\ref{sec:count} and~\ref{sec:five} for the documented test cases.

\end{document}